\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Relative pressure, finite determination and Bernoulli extensions of amenable actions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\hY}{h_Y}
\newcommand{\cE}{\mathcal E}
\newcommand{\dbar}{\bar d}
\newcommand{\dy}{\bar d_\nu}
\newcommand{\osc}[1]{\|#1\|_{\mathrm{osc}}}

\newcommand{\pr}{\mathbb P}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\Fo}{F\o lner}
\newcommand{\Rf}{\mathsf R}
\newcommand{\Hb}{H_{\rm b}}

\begin{document}
\begin{center}
{\LARGE\bfseries Relative pressure, finite determination\\[3pt]
and Bernoulli extensions of amenable actions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Can relative pressure tell whether a process in a stationary
environment is isomorphic, over that environment, to a product with
independent noise? We give a criterion for finite alphabets and
countably infinite amenable groups. We perturb a continuous
potential by functions with summable coordinate oscillations in
the fibre. Fr\'echet differentiability characterizes uniqueness
together with relative finite determination. To characterize a
Bernoulli product one must also check constancy of the relative
entropy across the ergodic components of the base and, at positive
relative entropy, essential freeness of the total action.

We match typical blocks and bound how many input words
can lead to each output word. Sparse random marks place the
blocks. Freeness lets us realize the finite statistics of the
marks inside the source. We obtain generic factor maps over a common
base. We also classify the stabilizers that survive finite
determination. On a one-point base the only additional
positive-entropy examples come from Bernoulli shifts of
quotients by finite normal subgroups.

We characterize stability of a constraint on an ergodic base
by exact extension of its pressure throughout any prescribed ball of perturbations.
For conditionally independent letters we compute the exact
uniform remainder in the pressure expansion. For the signs of
the M\"obius function over the squarefree mask it equals
$(6/\pi^2)\log\cosh(r/2)$ at oscillation radius $r$.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Which randomness does pressure detect?}\label{sec:problem}

Suppose a stationary binary sequence tells us where we may write a sign.
We see the whole sequence before we write anything. At each available
site we toss a fair coin, independently, and at every other site we
write zero. Can we change coordinates, keeping the given sequence
unchanged, so that we have an independent source of randomness at
\emph{every} site?

Write $\rho$ for the probability that a site is available. The
entropy available for the new source is $\rho\log 2$ per site.
There is an equally simple pressure calculation. Reward a positive
sign by $r$ and subtract its first-order contribution. At an available
site this leaves
\[
    \log\left(\frac{1+e^r}{2}\right)-\frac r2=\log\cosh(r/2).
\]
We shall see that $\rho$ times this quantity is the largest possible
remainder even if the reward can inspect the entire configuration,
subject to a bound $r$ on its total sensitivity to the letters.
When the environment is ergodic the change of coordinates is
possible. In a nonergodic environment two regions can have different
densities of available sites. The same pressure calculation holds,
yet the change of coordinates can fail.

The problem is to separate the information in this pressure estimate
from the other conditions needed for a product. This is the relative
pressure question posed by Austin \cite[Question~8.5]{Austin26}.
A second obstruction, already present in the absolute question, comes
from the group indexing the sites.

\subsection{Setting and main results}

Let $G$ be a countably infinite amenable group with identity $e$.
Let $S$ be an action of $G$ by homeomorphisms of a compact metrizable
space $Y$, and fix an invariant probability $\nu$ on $Y$. We use the
right shift
\[
                 (T^g x)_t=x_{tg},\qquad x\in A^G,
\]
where $A$ is a nonempty finite alphabet. Write $R^g=(S^g,T^g)$ and
let $\cE_\nu(A)$ be the compact space of invariant laws on $Y\times A^G$
with base law $\nu$. We call the sequence of coordinates $X=(X_t)_{t\in G}$
the name. All conditional distributions given $Y$ use the whole base
point. No bound on the entropy of the base is assumed.

For $\lambda\in\cE_\nu(A)$ write $\hY(\lambda)$ for its entropy
relative to $Y$, in nats per element of $G$. For a continuous real
potential $\phi$ use variational relative pressure
\[
   P_\nu(\phi)=\max_{\lambda\in\cE_\nu(A)}
                    \big(\hY(\lambda)+\lambda(\phi)\big),
   \qquad \lambda(\phi)=\int\phi\dd\lambda .
\]
A maximizer is a relative equilibrium. For a continuous real
perturbation $\psi$ let
\[
  \osc{\psi}=\sum_{t\in G}\sup_{\substack{y\in Y,\ x,x'\in A^G\\
                            x_s=x'_s\ \forall s\ne t}}
              |\psi(y,x)-\psi(y,x')| .
\]
This seminorm charges nothing for a function of the environment
alone. Its integral is fixed throughout the variational problem.
We say that $P_\nu$ is Fr\'echet differentiable at $\phi$ with
derivative $\mu\in\cE_\nu(A)$ if
\begin{equation}\label{eq:R}
 \Rf_\mu(r):=\sup_{\osc{\psi}\le r}
    \{P_\nu(\phi+\psi)-P_\nu(\phi)-\mu(\psi)\}=o(r)
                   \qquad(r\downarrow0).
\end{equation}
The potential $\phi$ itself need only be continuous. At an equilibrium
the remainder for each perturbation is nonnegative.

A law $\mu$ is \emph{relatively Bernoulli} if over $Y$ it is isomorphic
modulo null sets to $\nu\times p^G$ for a probability vector $p$ on
some finite alphabet. This means that the isomorphism commutes with
the actions and preserves the base point. A one-letter product is
allowed. A free action in this paper is essentially free, so almost
every point has trivial stabilizer.

\begin{thm}[Relative pressure criterion]\label{th:pressure}
Let $\mu$ be an equilibrium of $\phi$. It is the unique equilibrium
and relatively Bernoulli if and only if all three conditions hold.
\begin{enumerate}
\item The pressure satisfies \eqref{eq:R}.
\item The relative entropy of $\mu$ over the ergodic components of
      $\nu$ is almost surely constant.
\item If $\hY(\mu)>0$, the action $R$ on $(Y\times A^G,\mu)$ is free.
\end{enumerate}
Here the entropy in the second condition is computed after conditioning
on the component of the base. If the conditions hold, any finite
probability vector of entropy $\hY(\mu)$ can serve as $p$.
\end{thm}

The last two conditions can be tested using only values of the
pressure and its derivative. Section~\ref{sec:reading} gives the
tests. In particular, the pressure condition suffices on a free ergodic
base. It also suffices for $G=\Z$ with ergodic base. In the latter
case the pressure condition implies ergodicity of the total action,
and a positive-entropy ergodic transformation is aperiodic.

To describe the content of \eqref{eq:R} in general, couple two names
above the \emph{same} base point. Such an invariant coupling is a
joining over $Y$. Let
\[
       \dy(\mu,\lambda)=\min\pr(X_e\ne X'_e)
\]
over all these joinings. Existence follows by conditional independence
over $Y$, then compactness. We use the following form of relative
finite determination.
\begin{defn}\label{def:fd}
A law $\mu\in\cE_\nu(A)$ is \emph{relatively finitely determined}
if for every sequence $\lambda_j\in\cE_\nu(A)$,
\[
  \lambda_j\Rightarrow\mu,\quad
  \liminf_j\hY(\lambda_j)\ge\hY(\mu)
          \quad\Longrightarrow\quad \dy(\lambda_j,\mu)\longrightarrow0 .
\]
Here $\Rightarrow$ denotes weak convergence. The competing names
range over the full shift, with no ergodicity assumption.
\end{defn}

\begin{thm}[What the derivative gives]\label{th:fd}
For an equilibrium $\mu$, condition \eqref{eq:R} is equivalent
to uniqueness and relative finite determination. Suppose now that
$\nu$ is ergodic and that $\mu$ is relatively finitely determined.
Then $\mu$ is ergodic. At zero relative entropy it is a graph over $Y$.
At positive relative entropy there is a measurable assignment
$y\mapsto H_y$ of finite subgroups such that
\[
            \Stab_R(y,x)=H_y\quad\text{for $\mu$-almost every }(y,x).
\]
The subgroups form one finite conjugacy class. For any representative
$H$, restrict to $\{H_y=H\}$ with normalized measure.
The resulting extension for the group $N_G(H)/H$ is relatively
Bernoulli. Conversely, each graph and each extension with this
stabilizer and product description is relatively finitely determined.
\end{thm}

For a one-point base and positive entropy, $H$ is a finite normal
subgroup. The conclusion is a Bernoulli shift of $G/H$ viewed as an
action of $G$. These two indexing groups can give different answers
to the isomorphism question. Take $G=\Z\times\Z/2\Z$ and repeat each
independent fair bit of a sequence on both levels. Flipping levels
fixes the whole name. A nondegenerate Bernoulli shift of $G$ gives
this event probability zero. In Section~\ref{sec:examples} we obtain
a quadratic pressure bound for this law even on the full shift.

\subsection{Relation to previous work}

For the absolute problem, Austin \cite[Theorem~A]{Austin26} identifies
a pressure derivative with control of near maximizers in Ornstein's
distance. Our duality proof follows the finite transport argument
of \cite[Propositions 4.1 and 4.4]{Austin26}, with a choice of tests
depending continuously on the base. Related absolute dualities appear
in Climenhaga and Kumari \cite[Theorem~B]{CK} and Chazottes, Collet
and Redig \cite[Section~5]{CCR}. With the definition of Bernoulli in
\cite[p.~5]{Austin26}, the repeated-bit example necessitates a
qualification in the implication to Bernoullicity in Theorem~A and
in the formulation of Theorem~2.5 of \emph{version 1} of that preprint.
Section~\ref{sec:examples} gives direct estimates for both assertions.
We use no unrestricted isomorphism assertion for nonfree actions.

The isomorphism theory goes back to Ornstein \cite{Orn} and to
Ornstein and Weiss \cite{OW} for amenable groups. For a single
transformation the relative criterion is due to Thouvenot \cite{Tho}.
See Rahe \cite{Rahe}, Kieffer \cite{KieRel} and Austin
\cite[Definitions 11.3--11.4 and Theorem~11.5]{Austin18}.
An important antecedent in higher dimensions is Kammeyer's work
on relatively finitely determined $\Z^n$-actions \cite{Kam}.
For the dyadic case see Fieldsteel and Hasfura-Buenaga \cite{FH}
and the historical discussion in \cite[Introduction]{DP}.
For general countable amenable groups, Danilenko and Park
\cite[Sections 3--4]{DP} obtain relative isomorphism and factor
results by orbit equivalence. They explicitly discuss a formulation
using relative finite determination in their introduction. Their
intermediate factor theorem \cite[Theorem~4.9]{DP} assumes a
class-bijective base factor, so the projection is injective on almost
every orbit. The distinction matters when the total action is free
and the base action has stabilizers. We give a direct finite-alphabet
criterion on an arbitrary base and determine the extra cases when
the total action itself has stabilizers.

Our proof of the isomorphism step uses the Baire category method of
Burton and Rothstein, already applied to relative isomorphism
by Kammeyer \cite{Kam}, as noted in \cite[p.~307]{BKS}. The
use of matchings to construct injective dictionaries appears
in \cite{BKS} for transformations and \cite[Theorems 3.5 and 3.6,
Step 5 of the coding argument]{HKS} for amenable actions.
Our first step is to build the graph of a map whose joint law
is close to a prescribed joining. Its output law may still need
to be corrected. We match typical input and output
words, allowing several inputs for each output. The multiplicity
bound controls the information lost on each block.
We can then spend a small amount of entropy describing the pieces
of the code. There is no need to recover their locations from the
output. Relative finite determination of the target restores its
exact law. The method gives a residual set of factor graphs for
unequal as well as equal relative entropies.

Section~\ref{sec:extension} asks when a constrained calculation
can be transferred to the full shift. Our answer on an ergodic base
is an equivalence. Stability in relative Ornstein distance holds
if and only if a single continuous penalty can reproduce the
constrained pressure throughout a prescribed ball of perturbations,
for every radius. The penalty may depend on the radius.

The last section returns to the first example. The proof of its
sharp pressure bound uses only finite probability calculations,
and applies as well to nonuniform distributions depending on
the environment.

\section{The transport cost of a perturbation}\label{sec:pressure}

\subsection{Entropy on a fixed base}

All \Fo{} sets will be left \Fo{} sets unless specified otherwise.
Thus $|gF\triangle F|/|F|\to0$ for each $g\in G$. A statement as
$F$ becomes \Fo{} means that it holds along every such sequence
of nonempty finite sets. With our convention the mean ergodic
theorem uses these sets as well. Indeed the averages of
$(f\circ R^k-f)\circ R^t$ over $t\in F$ have $L^2$ norm at most
$\|f\|_2 |kF\triangle F|/|F|$, and the span of the functions
$f\circ R^k-f$ is dense in the orthogonal complement of the
invariant functions. For a name $X$ of law $\lambda$ over $Y$,
\begin{equation}\label{eq:ent}
 \hY(X)=\hY(\lambda)
  =\lim_F\frac{H(X_F\mid Y)}{|F|}
  =\inf_{0<|K|<\infty}\frac{H(X_K\mid Y)}{|K|}.
\end{equation}
Indeed, the sets $F\cap Kt$, with $t\in K^{-1}F$, cover $F$ with
multiplicity $|K|$. Expand their conditional entropies in one order
on $F$. Each site is counted $|K|$ times with at most the conditioning
it has in the expansion for $F$. Thus
\[
    |K| H(X_F\mid Y)
        \le\sum_{t\in K^{-1}F} H(X_{F\cap Kt}\mid Y)
        \le |K^{-1}F|H(X_K\mid Y).
\]
Division and passage to the limit give \eqref{eq:ent}. For fixed
$K$ the conditional block entropy is the infimum of the entropies
conditioned on finite partitions of $Y$ with $\nu$-null boundaries.
Such partitions can be taken increasing and generating, using
balls with null boundaries. This proves upper semicontinuity on
$\cE_\nu(A)$, hence existence of equilibria.

We use two further consequences. If two names with the same alphabet
are joined over $Y$ with mismatch $s$ at $e$, then
\begin{equation}\label{eq:Fano}
    |\hY(X)-\hY(X')|\le \Hb(s)+s\log |A|,
    \qquad \Hb(s)=-s\log s-(1-s)\log(1-s).
\end{equation}
Use $0\log0=0$. Given one block, specify the error indicators and
then the missing letters. Apply the entropy chain rule and
\eqref{eq:ent} in each direction. Also, convergence in $\dy$
implies weak convergence by a union bound on any fixed finite set of
sites and uniform approximation by functions local in the name.
The triangle inequality follows by making two joinings conditionally
independent over their common marginal.

If $X$ is a measurable factor of $(Y,Z)$ over $Y$, then
$\hY(X)\le\hY(Z)$. Approximate $X_e$ by a rule on $(Y,Z_K)$
with error $s$ arbitrarily small and $e\in K$. Such a rule can use
a finite partition of $Y$ with null boundaries. More generally,
whenever we have a predictor of this kind,
\[
 H(X_F\mid Y)\le H(Z_{KF}\mid Y)+|F|(\Hb(s)+s\log|A|).
\]
Since $|KF\setminus F|=o(|F|)$, this proves the assertion. In
particular, the rate in \eqref{eq:ent} is preserved by isomorphisms
over $Y$.

\subsection{A duality with continuous dependence on the environment}

\begin{prop}\label{prop:dual}
For $\lambda,\mu\in\cE_\nu(A)$,
\[
           \dy(\lambda,\mu)=
        \sup_{\osc{\psi}\le1}(\lambda-\mu)(\psi).
\]
Perturbations local in the name suffice.
\end{prop}

\begin{proof}
Change the letters of a name one at a time in a joining over $Y$.
Continuity and invariance bound the difference of the integrals by
the mismatch at $e$ times $\osc{\psi}$.

In the other direction let $c_F$ be the integral over $y$ of the
least expected normalized Hamming distance between the conditional
laws on $A^F$. Each invariant joining gives $c_F\le\dy(\lambda,\mu)$.
For the reverse limiting inequality, choose optimal block couplings
measurably. The constraints are the row and column sums of a finite
matrix and we can choose the first optimal basic solution in a fixed
list of bases. Lift to complete names by conditional distributions
given $y$ and the two blocks. Average the resulting coupling over
the simultaneous translates by $t\in F$. Its cost at $e$ is $c_F$.
Any weak limit along \Fo{} sets is invariant, has the required
marginals and still shares the same base point. Hence
\begin{equation}\label{eq:finitecost}
                        \lim_F c_F=\dy(\lambda,\mu).
\end{equation}

For fixed $F$, finite Kantorovich duality for normalized Hamming
distance tests the two conditional block laws by a single
$1$-Lipschitz function. The tests vanishing at a fixed word form
a compact polytope, each with supremum norm at most one. Select at
each $y$ the first maximizing vertex. This gives a finite measurable
partition of $Y$. Replace its indicator vector by continuous
probability weights arbitrarily close in $L^1(\nu)$. For example,
approximate on disjoint compact subsets of the parts and fill the
remaining weight with the first vertex. The resulting convex
combination $\psi(y,x_F)$ has oscillation at most $1/|F|$ at each
site of $F$ and zero elsewhere. Its difference of integrals can
be made arbitrarily close to $c_F$. Now use \eqref{eq:finitecost}.
\end{proof}

\subsection{From the derivative to finite determination}

Let $D_\phi(\lambda)=P_\nu(\phi)-\hY(\lambda)-\lambda(\phi)$.
Proposition~\ref{prop:dual} and interchange of two suprema give
\begin{equation}\label{eq:profile}
        \Rf_\mu(r)=\sup_{\lambda\in\cE_\nu(A)}
                  \big\{r\dy(\lambda,\mu)-D_\phi(\lambda)\big\}.
\end{equation}
In particular, \eqref{eq:R} holds at an equilibrium if and only if
\begin{equation}\label{eq:near}
    D_\phi(\lambda_j)\longrightarrow0
       \quad\Longrightarrow\quad \dy(\lambda_j,\mu)\longrightarrow0 .
\end{equation}
For necessity, divide the inequality for a single $\lambda_j$ in
\eqref{eq:profile} by $r>0$ and let $j\to\infty$ before $r\downarrow0$.
For sufficiency, when $D_\phi>r$ the expression in braces is
nonpositive, and on $D_\phi\le r$ the distances tend uniformly to
zero by \eqref{eq:near}.

Condition \eqref{eq:near} implies uniqueness by considering a
constant sequence. It implies relative finite determination since
each sequence in Definition~\ref{def:fd} has deficit tending to
zero. Conversely, uniqueness forces weak convergence of every
maximizing sequence by compactness and upper semicontinuity.
Its entropy tends to $\hY(\mu)$ by continuity of $\phi$. Relative
finite determination then gives \eqref{eq:near}. This proves
the first assertion of Theorem~\ref{th:fd}.

\begin{cor}\label{cor:stable}
The same equivalence holds with a closed invariant constraint
$W\subset Y\times A^G$ if the following stability condition holds at
$\mu$. Whenever $\lambda_j\Rightarrow\mu$ in $\cE_\nu(A)$, there
are $\lambda'_j\in\cE_\nu(A)$ supported on $W$ with
$\dy(\lambda_j,\lambda'_j)\to0$. The potential need only be
continuous on $W$, and the perturbations use the ambient seminorm.
\end{cor}
\begin{proof}
The duality still tests the same pairs of measures. The preceding
argument gives the equivalence with relative finite determination
tested inside the constraint. For tests from outside, replace
$\lambda_j$ by $\lambda'_j$ and use \eqref{eq:Fano}.
\end{proof}

\section{Independent targets and typical words}\label{sec:independence}

We will replace the output of a code by a prescribed stationary
process. Here are the two information estimates we need. The first
controls the replacement cost for an independent target. The second
specifies how many inputs we may send to each output word when the
target has dependencies.

\begin{lem}[Product estimate]\label{lem:product}
Let $p$ be strictly positive on a finite alphabet $B$. If the name
$Z\in B^G$ has law $\lambda$ over $Y$ and $Z_e$ has marginal $q$,
then
\begin{equation}\label{eq:product}
 \dy(\lambda,\nu\times p^G)
   \le \sqrt{\tfrac12\left(-\sum_{b\in B}q(b)\log p(b)-\hY(Z)\right)} .
\end{equation}
In particular the independent product is relatively finitely determined.
\end{lem}

\begin{proof}
For fixed $y$ generate the letters on a finite $F$ in a fixed
order. Couple each conditional law given the preceding letters
maximally to $p$, using fresh randomness and conditioning on the
entire pair of pasts in this procedure. The second name has independent
letters of law $p$. By Pinsker's inequality and concavity of the
square root the mean mismatch, averaged also over $y$, is at most
the square root of
\[
        \frac1{2|F|}\int \KL(\lambda_y|_F\,\|\,p^F)\dd\nu(y).
\]
Here $\KL$ denotes relative entropy of probability vectors, and we
used its chain rule. Expand the divergence and apply
\eqref{eq:finitecost} and \eqref{eq:ent}. When the target vector
has zero entries one may simply use its support as the alphabet
of the product in the isomorphism construction.
\end{proof}

The next lemma is a relative mean version of the Shannon--McMillan
theorem. We include the random ordering argument to make clear that
the words can occupy sets of many different shapes. See Kieffer
\cite{Kie} for the amenable group setting.

\begin{lem}\label{lem:smb}
Let $(Y,X)$ be ergodic with law $\alpha$ over $Y$. Write
$\alpha_y[X_F]$ for the conditional mass at the observed word.
As $F$ becomes \Fo{},
\[
       -|F|^{-1}\log\alpha_y[X_F]\longrightarrow \hY(X)
                                 \quad\text{in }L^1 .
\]
\end{lem}

\begin{proof}
Attach independent uniform marks $(U_t)_{t\in G}$ in $[0,1]$,
independent of $(Y,X)$. For $K\subset G$ let $I_K$ be the negative
logarithm of the conditional probability of the observed letter
$X_e$, given $Y$, all marks and the letters $X_s$ for $s\in K$ with
$U_s<U_e$. More formally these last variables take a dummy value
if the inequality fails. Use $I_G$ for the full past in this order.

Given $\eta>0$, a finite $K_0$ suffices for
\begin{equation}\label{eq:mart}
      \|I_K-I_G\|_1<\eta
                \qquad(K_0\subset K\subset G).
\end{equation}
For each letter the conditional probabilities are orthogonal
projections of an indicator in $L^2$. The projections for increasing
finite $K_0$ converge to the full projection, and the error only
decreases at every intermediate subspace. The truncated function
$\min(-\log s,M)$, with value $M$ at zero, is Lipschitz on $[0,1]$.
Truncation costs uniformly little because for any conditioning
\[
                \pr(I_K>u)\le |A|e^{-u},\qquad u\ge0.
\]
This follows by summing the masses of the letters whose conditional
mass is less than $e^{-u}$. These observations prove \eqref{eq:mart}.

The chain rule in order of the marks gives the sum of
$I_{Ft^{-1}}\circ R^t$ for $t\in F$, where $R$ now shifts the marks
as well. Except at $o(|F|)$ sites, $K_0t\subset F$.
Thus by \eqref{eq:mart} we can replace the summands by translates
of $I_G$ with normalized $L^1$ error tending to zero. For the
exceptional sites use $\E I_K\le\log|A|$. The product with the
independent marks is ergodic since the mark shift is mixing.
The mean ergodic theorem gives a constant limit for the average of
$I_G$ (which is in $L^2$ by the tail bound). Its value follows
by taking expectations and using \eqref{eq:ent}.
\end{proof}

In particular, any fixed probability tolerance and any fixed
accuracy in the normalized logarithms are achieved on \emph{all}
large enough sets with sufficiently small boundary under a fixed
finite list of left translations. Otherwise a diagonal choice would
give a \Fo{} sequence contradicting the lemma. The same convention
applies to empirical averages of finitely many bounded tests under an
ergodic law, by the mean ergodic theorem. We shall use both facts for
the random pieces of a code.

\section{Placing blocks at small entropy cost}\label{sec:shapes}

A code defined on one large finite set does not yet give a rule
commuting with the group. We need many disjoint copies of good finite
sets. Their shapes may vary and their centres need not be in them.
The following construction lets us pay for the locations and shapes
by the entropy of a sparse field of marks.

For finite $K\ni e$ put $\partial_K F=\{t\in F:Kt\not\subset F\}$.
Call a nonempty shape $F$ good for $(K,\eta,N)$ when
\[
                   |F|\ge N,\qquad |\partial_K F|\le \eta |F|.
\]
Increasing $K$ and $N$ and decreasing $\eta>0$ gives the tests for
being sufficiently \Fo{} used below.

\begin{lem}[Sparse marks]\label{lem:marks}
Given $K,\eta,N$ and $\delta>0$, there is a shift-equivariant
rule from a field of independent identically distributed finite
marks of single-site entropy less than $\delta$ to disjoint tiles
$F_c c$, $c\in G$. The shape $F_c$ may be empty. It is determined
by the marks on $Wc$, and $F_c$ lies in a fixed finite set, for
some finite $W$ and uniformly in $c$. With probability greater
than $1-\delta$, the identity lies in a tile of good shape.
For any prescribed finite window the probability that it lies in one
tile can simultaneously be made greater than $1-\delta$.
\end{lem}

\begin{proof}
Take a finite set $D$ which is very invariant under right
translations by the required elements. A mark is positive with
probability $C/|D|$ and otherwise zero. Positive marks are uniform
on $\{1,\ldots,M\}$. At $t$ select the site in $Dt$ with smallest
positive mark, breaking ties in a fixed order of the offsets in $D$.
Leave $t$ uncovered if there is no positive mark. All sites selecting
$c$ form $F_c c$. Thus $F_c\subset D^{-1}$ and $W=DD^{-1}$
suffices.

The probability that $t$ is uncovered is at most $e^{-C}$. For
$k\in G$, the probability that $t,kt$ fail to select the same
positive centre is at most
\begin{equation}\label{eq:common}
            e^{-C}+\frac{C|Dk\triangle D|}{|D|}
                          +\frac{C^2}{2M}.
\end{equation}
Exclude a positive mark in the symmetric difference and any
equal pair of positive marks in $Dt$. Off these events, if $t$
is covered the choices agree. Take $C$ large, then $M$ large, and
finally $D$ large and sufficiently right invariant for the finite
list. Such sets exist by inversion of left \Fo{} sets. The entropy
$\Hb(C/|D|)+(C/|D|)\log M$ then tends to zero at fixed $C,M$.

For a shift-invariant marked law, the fraction of sites in tiles
of shape $F\ne\varnothing$ is $|F|\pr(F_e=F)$. More generally
the expected contribution at the identity from a quantity assigned
to each covered site equals the expected sum of contributions in
the tile with centre $e$, provided the assignment is equivariant.
Indeed, the event that the identity is at offset $t$ in a tile
means that its centre is $t^{-1}$, so invariance moves this centre
to $e$ and the site to $t$. In particular,
\begin{align*}
 \sum_F |F|\pr(F_e=F)&=\pr(e\text{ is covered}),\\
 \E|\partial_K F_e|
       &=\pr(e\text{ is covered and }K\text{ is not contained
                                 in its tile}).
\end{align*}
The latter is bounded by the sum of \eqref{eq:common} over $K$.
The fraction of sites in tiles with excessive boundary is at most
$\eta^{-1}\E|\partial_K F_e|$. The fraction in tiles of size less
than $N$ is at most $NC/|D|$ since a centre has a positive mark.
These bounds and a union bound in \eqref{eq:common} for the
prescribed window prove the lemma.
\end{proof}

The marks in this lemma can be independent of a given action. To
produce a factor of the action, we need them to be functions of the
input. Only finitely many joint statistics with the input will
matter. Here is the precise version of the random colouring
argument used in the weak containment theorem of Ab\'ert and
Weiss \cite{AW}.

\begin{lem}[Realizing finite statistics]\label{lem:colour}
Let $R$ be a free probability-preserving action of $G$ on a
standard probability space $(L,\alpha)$. Fix a finite $W\subset G$,
a probability vector $p$ on a finite set $D_0$, finitely many
measurable events $E_i$ in $L$ and a tolerance $\tau>0$.
There exists a measurable mark $m:L\to D_0$ such that for all
the events and all words $v\in D_0^W$,
\[
 \left|\alpha\{z\in E_i:(m(R^t z))_{t\in W}=v\}
                     -\alpha(E_i)p^W(v)\right|<\tau .
\]
\end{lem}
\begin{proof}
The source is nonatomic, since an atom in a free orbit would
have infinitely many disjoint translates of the same positive mass.
Take increasing finite partitions separating points on a conull
set. Colour their atoms independently with law $p$ at a given
level. For almost every $z$ the points $R^t z$, $t\in W$, eventually
lie in distinct atoms, by freeness. For almost every independent pair
$z,z'$ the same is true of both lists together, by nonatomicity.
The first moment of the random frequency in the display therefore
converges to the indicated product and the second moment to its
square, by bounded convergence. The list of tests is finite, so
some deterministic colouring succeeds.
\end{proof}

In particular, any finite list of rejection events, one for each
possible shape at the identity, can be tested against the choice
of shape. We may first fix the shapes and then choose $\tau$.
This order permits extremely large finite lists. We also include
the whole space among the events to control the marginal entropy
of the actual marks by continuity.

\section{A factor code with nearly the required output entropy}
\label{sec:coding}

Consider an ergodic joining $\theta$ of two names $X\in A^G$
and $Z\in B^G$ over $Y$. Set
\[
               a=\hY(X),\qquad b=\hY(Z),\qquad a\ge b.
\]
On a large block of size $n$, there are typically about $e^{an}$
input words and $e^{bn}$ output words once the environment has
been specified. A map sending around $e^{(a-b)n}$ inputs to each
output should preserve the desired output entropy. The difficulty
is that $\theta$ may permit very few outputs for a given input.
The conditional weights in $\theta$ will supply precisely the
counting inequality that a matching needs.

\begin{prop}[Approximation by a graph]\label{prop:graph}
Suppose the action on $(Y,X)$ is free. Given a weak neighbourhood
of $\theta$ and $\eps>0$, there is a measurable equivariant
$Z'=f(Y,X)$ such that the law of $(Y,X,Z')$ is in the neighbourhood
and $\hY(Z')\ge b-\eps$.
\end{prop}

\begin{proof}
Choose finitely many real continuous tests of absolute value at
most one, all reading names on a finite $K\ni e$. Control of
their integrals within a sufficiently small tolerance implies
membership in the neighbourhood, by uniform approximation. We
use a parameter $\eta>0$ which can be arbitrarily small and
a minimum tile size $N$ which can be arbitrarily large.

\subsect{Typical pairs}
Write $\alpha_y,\beta_y$ for the two conditional name laws of
$\theta$ given $y$. For a shape $F$ of size $n$, call $(y,u,v)$,
$u\in A^F$, $v\in B^F$, good if
\begin{align}
 e^{-(a+\eta)n}\le \alpha_y[u]&\le e^{-(a-\eta)n},\nonumber\\
 e^{-(b+\eta)n}\le \beta_y[v]&\le e^{-(b-\eta)n}\label{eq:typ}
\end{align}
and for each test $l$ we have
\begin{equation}\label{eq:joint}
  \left|\frac1n\sum_{t\in F\setminus\partial_K F}
      l(S^t y,T^t u,T^t v)-\theta(l)\right|<\eta .
\end{equation}
The notation for shifted words uses only entries available on $F$.
Call a shape admissible if it passes a sufficiently strong fixed
boundary test and has size at least $N$. By Lemma~\ref{lem:smb}
and the mean ergodic theorem the test and minimum size can be
chosen so that every admissible shape has
$|\partial_K F|\le\eta n$ and probability of a bad triple less
than $\eta$ under $\theta$. In particular the measure of bad
triples is controlled on average over the environment. We do
not require a common set of environments good for all shapes.

\subsect{Choosing an output}
At each $y$ retain the input words of positive mass for which
the conditional probability of a good triple exceeds $1/2$.
Their complement has mass at most $2\eta$ after integration in $y$.
Join a retained word to each output giving a good triple with
positive conditional joint mass. For any set $V$ of retained
words, with neighbour set $N(V)$, the total mass of good pairs
starting in $V$ gives
\begin{equation}\label{eq:hall}
     \tfrac12 |V| e^{-(a+\eta)n}\le |N(V)| e^{-(b-\eta)n}.
\end{equation}
Make $M_n=\lceil 2e^{(a-b+2\eta)n}\rceil$ copies of each output.
Hall's marriage theorem now gives a map $q_{F,y}$ along the edges,
with at most $M_n$ preimages for each output. All the choices can
be made measurably, using Borel versions of conditional probabilities
and the first admissible matching in a fixed finite order.
The estimate that will be used for decoding is
\begin{equation}\label{eq:list}
          \log M_n\le (a-b+2\eta)n+\log 3 .
\end{equation}
In particular, equal rates cause no difficulty at finite $n$.

\subsect{Selecting and marking the tiles}
Use Lemma~\ref{lem:marks} with independent marks external to the
source. Choose them so the site mass outside admissible tiles
is less than $\eta$ and their single-site entropy is less than
$\eta/2$. On a tile $F_c c$, use the input
\[
              \big(S^c y,(x_{tc})_{t\in F_c}\big).
\]
An admissible tile is accepted if this input word was retained
in its environment. The expected site mass of admissible tiles
that fail acceptance is
\[
 \sum_{F\ \mathrm{admissible}} |F|\pr(F_e=F)
          \pr_{\alpha}(X_F\text{ is rejected at }Y)
       \le 2\eta .
\]
Here $\alpha$ is the law of $(Y,X)$. We used the counting identity
in Lemma~\ref{lem:marks} and independence of the external marks.

Fix the marking parameters. The sum with the joint probabilities
in place of the products can be tested by Lemma~\ref{lem:colour}
on the source using the shape window $DD^{-1}$, one rejection
event per admissible shape, and the whole space. The coefficients
$|F|$ and the numbers of events and patterns are now fixed. Choose
the accuracy so that deterministic marks of the source have
entropy less than $\eta$ and the site mass outside accepted tiles
is less than $4\eta$. The resulting marks need not be independent.
This is the only use of freeness in the construction.

\subsect{Writing the names}
For each accepted tile write the word
$q_{F_c,S^c y}((x_{tc})_{t\in F_c})$ at its sites in order of
their offsets. Set all remaining entries equal to a fixed letter.
The rule is measurable and equivariant. Indeed translation by $g$
moves the centre $c$ to $cg^{-1}$ in the shifted name and keeps the
offsets and the input at the centre unchanged.

For a test $l$, transfer its contributions from the interior of
each accepted tile to the centre. By \eqref{eq:joint} the expected
sum at the identity differs from $\theta(l)$ times the mass of
accepted sites by at most $\eta$. Boundaries of accepted tiles
have mass at most $\eta$, and all remaining sites have mass at
most $4\eta$. Accounting also for the missing fraction of
$\theta(l)$ gives error at most $10\eta$ in the integral.

\subsect{Counting the discarded information}
Fix the marking rule and consider a large \Fo{} set $L$. Locating
a single tile may cost many bits. We describe the sparse marks
once for the entire set. Given
$Y$ and $Z'_L$, specify the marks on
\[
             W L,\qquad W=\{e\}\cup D\cup DD^{-1}D .
\]
Indeed centres meeting $L$ are in $DL$ and each shape at $c$ is
determined on $DD^{-1}c$. The total entropy of the marks used
is at most $|WL|\eta$. Every tile meeting $L$ but crossing its
boundary has its sites in $L$ among $\partial_{D^{-1}D}L$.
Here $D$ was fixed before $L$ grew, so this accounts for $o(|L|)$
sites in $L$.

For every admissible tile wholly in $L$ specify one bit indicating
acceptance. There are at most $|L|/N$ such tiles. Once this information
is supplied, the list of possible inputs on each accepted whole
tile of size $n$ has at most $M_n$ entries by \eqref{eq:list}.
For each remaining site specify its entire letter. Conditional
entropy is bounded by the logarithm of the number of possibilities
given this information. Taking expectations therefore gives
\begin{align*}
 H(X_L\mid Y)
 &\le H(Z'_L\mid Y)+|WL|\eta
                  +\frac{|L|}N(\log 2+\log 3)\\
 &\hspace{9mm} +|L|(a-b+2\eta)
                    +(4\eta|L|+o(|L|))\log|A|.
\end{align*}
Divide by $|L|$ and let $L$ become \Fo{}. The input rate $a$
cancels. Consequently
\[
       \hY(Z')\ge b-3\eta-4\eta\log |A|-\frac{\log6}{N}.
\]
Taking $\eta$ small and $N$ large proves both assertions.
\end{proof}

\section{Exact marginals, factors and isomorphisms}\label{sec:factors}

There are two ways to use an approximate joint law. In the first
we approximate a joining by graphs and correct the target marginal.
In the second we perturb one marginal and lift it back to a joining
without losing entropy. The second argument will also let us take
arbitrary intermediate factors.

\subsection{Density of graphs over the base}

\begin{thm}[Relative factor graphs]\label{th:graphs}
Let $\alpha\in\cE_\nu(A)$ and $\beta\in\cE_\nu(B)$ be ergodic,
and let $\alpha$ be free. Suppose $\hY(\alpha)\ge\hY(\beta)$ and
$\beta$ is relatively finitely determined. Among the ergodic
joinings over $Y$ with these marginals, the graphs of factors
from the first system onto the second form a dense $G_\delta$.
If the rates are equal, both systems are free and both are
relatively finitely determined, the graphs of isomorphisms
over $Y$ form a dense $G_\delta$.
\end{thm}
\begin{proof}
The space in question is nonempty by ergodic decomposition of
the relatively independent joining. Its marginals, being ergodic,
are preserved almost surely in this decomposition. Ergodic laws
are a $G_\delta$ among the invariant laws on a compact metrizable
space. Indeed nonextreme points form the countable union of the
compact sets of midpoints of pairs a distance at least $1/n$ apart.
Thus the space of ergodic joinings with the given marginals is
a Baire space.

For each $m\ge1$, require that $Z_e$ can be predicted from $(Y,X)$
with probability of error less than $1/m$. This defines an open
set. Any successful predictor can be approximated in probability
by one using a finite block of $X$ and a finite partition of $Y$
with null boundaries. The error of each such predictor is continuous
on the space of joinings.

Starting with any ergodic joining $\theta$, use
Proposition~\ref{prop:graph} with shrinking neighbourhoods and
errors tending to zero. The graph outputs $Z'_j$ have laws $\beta_j$
over $Y$ converging weakly to $\beta$, with
$\liminf_j\hY(\beta_j)\ge\hY(\beta)$. Join $\beta_j$ to $\beta$
over $Y$ at cost $\dy(\beta_j,\beta)\to0$. Lift to the graph of
$Z'_j$ by conditional independence over $(Y,Z'_j)$. Some ergodic
component has cost at most the mean and preserves both the graph
law and the target law, since each of these two laws is ergodic.
In that component $(Y,X,Z'_j)$ still has the prescribed graph
law. Replacing $Z'_j$ by $Z$ affects a test on any fixed window
by a quantity tending to zero. The resulting joinings of $(Y,X,Z)$
therefore converge to $\theta$ and the graph output is a predictor
with error tending to zero. This proves density of each open set.

An infimum error zero means the conditional law of $Z_e$ is a
point mass almost surely. Equivariance gives the entire name by
countability. The intersection of the open sets consists precisely
of factor graphs. Under the additional assumptions we can intersect
also the open dense sets in the other direction. The two graph
relations then give mutually inverse maps over $Y$.
\end{proof}

\subsection{Lifting a convergent marginal}

Call convergence \emph{with entropy} weak convergence together
with convergence of $\hY$. Upper semicontinuity shows that this
is the hypothesis of Definition~\ref{def:fd}.

\begin{lem}\label{lem:lift}
Let $(Y,X,Z)$ have any invariant law $\theta$, with finite name
alphabets. If $(Y,X_j)$ converges weakly to $(Y,X)$ over
the fixed base, one can extend these laws to invariant laws
$(Y,X_j,Z_j)$ converging weakly to $\theta$ with
\begin{equation}\label{eq:lift}
 \liminf_j \big(\hY(Z_j)-\hY(X_j)\big)\ge\hY(Z)-\hY(X).
\end{equation}
When the input converges with entropy, both $(Y,X_j,Z_j)$
and $(Y,Z_j)$ converge with entropy to their respective limits.
\end{lem}
\begin{proof}
Set $a=\hY(X)$ and $c=\hY(X,Z)$. Use independent external marks
as in Lemma~\ref{lem:marks}, treating uncovered sites as singleton
tiles. For each possible shape $F$ choose a Borel kernel for
$Z_F$ given $Y,X_F$ under $\theta$, with arbitrary values on null
inputs. Draw the output words independently on the tiles given
the partition and $(Y,X_j)$, using the kernel on each shape at
its centre. For singletons use the kernel for $\{e\}$ at the
site itself. The result is invariant.

For a fixed marking rule the integrals of local tests converge
as $j\to\infty$ to those of the construction with input $X$.
Only finitely many tiles can meet the test window and only
finitely many shapes occur. The kernels use a finite input block
and bounded measurable functions of $y$. Approximate these
functions in $L^1(\nu)$ by continuous functions. The error bound
is uniform in $j$ since the base marginal is fixed. With the
exact input, all tests supported on a window lying in a single
tile have the right expectation conditional on the partition.
Thus the weak error can be made arbitrarily small on any fixed
finite list.

For a sufficiently \Fo{} shape $F$, with exact input, the mean
entropy of the output kernel is
\[
 H(Z_F\mid Y,X_F)=H(X_F,Z_F\mid Y)-H(X_F\mid Y)
                      \ge |F|(c-a-\eta)
\]
by \eqref{eq:ent}. The mean entropy of this same kernel with
input $X_j$ tends to the displayed left side, by the preceding
$L^1$ approximation. Choose a partition rule with site mass
at least $1-\eta$ in such shapes. For a large \Fo{} set $L$,
bound $H((Z_j)_L\mid Y,(X_j)_L)$ below by conditioning further
on all of $X_j$ and the partition and retaining only whole good
tiles in $L$. Their kernel entropies add conditionally on the
full input and partition. The averaging is over both, so the
entropy used for a tile of shape $F$ at $t$ is that of the chosen
kernel evaluated at $S^t y$ and the input on $Ft$. Boundary tiles affect
$o(|L|)$ sites, since all shapes and offsets lie in fixed finite
sets. By the counting identity of Lemma~\ref{lem:marks}, division
by $|L|$ and passage to the limit give
\[
 \liminf_j\big(\hY(X_j,Z_j)-\hY(X_j)\big)
       \ge (1-\eta)\max(0,c-a-\eta)
\]
for this fixed rule. We used independence of the marks from the
input in averaging the kernel entropy at each centre.

Take a diagonal sequence of rules, letting $\eta\to0$ and the
common-tile probability tend to one on increasing windows. For
each rule let $j$ first be large enough for its finitely many
tests and its entropy bound up to an error tending to zero.
This gives the lower bound $c-a$ for the liminf of the joint rate
minus the input rate. In the other direction, the difference
\begin{equation}\label{eq:condrate}
 \hY(X,Z)-\hY(Z)=\inf_{0<|F|<\infty}|F|^{-1} H(X_F\mid Y,Z_F)
\end{equation}
is upper semicontinuous in the joint law. The limit formula is
the difference of the two block rates. The infimum follows from
the covering argument of \eqref{eq:ent}, conditioning first on
all the $Z$ letters of the large set and then keeping only those
of each subblock. Each term is upper semicontinuous using base
partitions as in Section~\ref{sec:pressure}. Subtract this upper bound
from the lower bound just obtained to get \eqref{eq:lift}. If the
input rates converge to $a$, both the joint and output rates
therefore have the required lower limits. Upper semicontinuity
gives convergence of both rates.
\end{proof}

\begin{cor}\label{cor:factors}
Relative finite determination passes to finite-alphabet factors
over $Y$ and is closed in $\dy$. In particular, every relatively
Bernoulli extension in our setting is relatively finitely determined.
\end{cor}
\begin{proof}
If $X$ is a factor of $(Y,Z)$, lift a test sequence $X_j$ by
Lemma~\ref{lem:lift} using the graph of the factor. If $Z$ is
relatively finitely determined, couple $Z_j$ to $Z$ at cost
tending to zero and glue to the lifted law. Predict $X_e$ from
$Y,Z_K$ with arbitrarily small error, using a finite partition of
$Y$ with null boundaries. The error on $X_j,Z_j$ tends to this
same error. The predictions disagree with probability at most
$|K|\dy(Z_j,Z)$, where the distance denotes that of their laws
over $Y$. Take $j\to\infty$ before improving the prediction.
This proves the factor assertion. Apply it to Lemma~\ref{lem:product}
on the support of the probability vector for the last assertion.

For closure, let $\lambda_j$ converge with entropy to $\lambda$.
For any relatively finitely determined $\mu$ on the same alphabet,
lift this sequence using an optimal joining of $\lambda$ with $\mu$.
The lifted second marginals approach $\mu$ in $\dy$, and the
joining costs tend to $\dy(\lambda,\mu)$. Hence
$\limsup_j\dy(\lambda_j,\lambda)\le2\dy(\lambda,\mu)$.
This proves closure.
\end{proof}

\subsection{What finite determination implies before freeness}

\begin{lem}\label{lem:mix}
A relatively finitely determined law $\mu$ is mixing over its base
in the following sense. For finitely many bounded measurable
functions $f_i$ on $Y\times A^G$,
\begin{equation}\label{eq:mix}
 \left\|\E_\mu\left(\prod_i f_i\circ R^{t_i}\mid Y\right)
     -\prod_i \E_\mu(f_i\mid Y)\circ S^{t_i}\right\|_1\longrightarrow0
\end{equation}
as $t_i t_j^{-1}$ leaves every finite set for $i\ne j$.
Every invariant event is measurable over $Y$ modulo null sets.
If $\hY(\mu)=0$, the name is a measurable function of $Y$.
\end{lem}

\begin{proof}
Use the random tiles of Lemma~\ref{lem:marks}, again making
singletons of uncovered sites. On each tile draw the restriction
of the name from $\mu_y$, independently given $y$ and the partition.
The laws $\lambda_n$ so obtained approach $\mu$ weakly as the
common-tile probabilities tend to one on each finite window.
For every finite $L$, condition also on the partition. The entropy
of the resulting block is the sum over the nonempty intersections
of $L$ with the tiles. Integrating over $y$ gives at least
$\hY(\mu)$ times the size of each intersection by \eqref{eq:ent},
since the partition is independent of $Y$. Hence
$\hY(\lambda_n)\ge\hY(\mu)$ and $\dy(\lambda_n,\mu)\to0$.

At fixed $n$, the name can be generated using, besides $Y$, the marks,
independent uniform variables at potential centres and independent
uniform variables for singletons. Thus, conditionally on $Y$,
windows separated by a sufficiently large finite set are independent.
Indeed each window consults randomness only in a fixed finite
enlargement of that window. For bounded $f_i$ local in the name,
replacing $\mu$ by $\lambda_n$ in \eqref{eq:mix} costs at most a
constant times $\dy(\lambda_n,\mu)$ by a joining and a union bound,
uniformly in the translates. At fixed $n$ the new expression vanishes
for sufficiently separated windows. This proves \eqref{eq:mix}
first for local tests and then for bounded measurable ones by
$L^1(\mu)$ approximation with the same supremum bounds. Apply it
twice to the indicator of an invariant event to get zero conditional
variance.

For the entropy-zero assertion, fix $n$ and couple $X$ with a name
$Z$ from $\lambda_n$ optimally over $Y$. Every finite $L$ has a
subset $J$ of size at least $c_n|L|$, $c_n>0$, on which the $Z_t$
are independent given $Y$. Select greedily, excluding at each step
only the finite set of positions with intersecting randomness
windows. By conditional independence, then subadditivity after
conditioning on $X_L$,
\[
       |J|\, I(X_e;Z_e\mid Y)
       \le I(X_L;Z_J\mid Y)
       \le H(X_L\mid Y),
\]
where $I$ is conditional mutual information. Let $L$ become \Fo{}
at fixed $n$. If $\hY(X)=0$, the single-letter information vanishes.
Thus $H(X_e\mid Y)=H(X_e\mid Y,Z_e)$. The latter tends to zero
as $n\to\infty$ by the error bound used in \eqref{eq:Fano}.
All letters are therefore determined by $Y$.
\end{proof}

\begin{cor}\label{cor:erg}
Over an ergodic base, a relatively finitely determined extension
is ergodic. It is relatively Bernoulli if its rate is zero or its
total action is free.
\end{cor}
\begin{proof}
Ergodicity and the zero-rate case follow from Lemma~\ref{lem:mix}.
For positive rate take a finite probability vector of that entropy,
which exists by continuity of entropy on sufficiently large
simplices. Its product with the base is ergodic by mixing of the
independent shift. It is free since for each $g\ne e$ we can
test equality of the letters in infinitely many disjoint pairs
$t,tg$. The probability of agreement on every pair is zero.
Use Corollary~\ref{cor:factors} and Theorem~\ref{th:graphs} to
obtain the isomorphism. This also works for every prescribed
probability vector of that entropy.
\end{proof}

\section{The group seen by a finitely determined extension}
\label{sec:stabilizers}

Assume in this section that $\nu$ is ergodic and $\hY(\mu)>0$.
There are two questions about stabilizers. The first is their
size. Finiteness for ergodic actions of positive entropy is
known in greater generality, see Meyerovitch
\cite[Theorem~1.1, Lemma~2.4 and the discussion of Weiss]{Mey}.
The second is whether one can predict the stabilizer of a name from
the environment. We prove both facts directly for relatively
finitely determined laws and then check what happens to the
\emph{competing} laws in Definition~\ref{def:fd}.

\subsection{Reading the stabilizer from the base}

For a fixed $g\in G$ let $E_g$ be the event that $R^g$ fixes
$(y,x)$ and put $p_g(y)=\pr(E_g\mid Y=y)$. If $g$ has a finite
conjugacy class, its centralizer has finite index and is infinite.
Since $E_g$ is invariant under the centralizer, two copies of
$1_{E_g}$ in \eqref{eq:mix} along that subgroup give
$p_g=p_g^2$ almost surely.

If $g$ has infinite conjugacy class, put
\[
              v(y)=1-\sum_{a\in A}\mu_y[X_e=a]^2.
\]
This is the chance of disagreement of two independent draws at the
same site in the environment $y$. On $E_g$ one has $X_t=X_{tg}$.
Apply \eqref{eq:mix} to $1_{E_g}$ and two different letter indicators
at the sites $t,tg$, and sum over the two letters. Since $S^g y=y$
where $p_g(y)>0$ up to null sets, the two conditional letter laws
there are identical. It follows that
\begin{equation}\label{eq:fc}
     \int p_g(y)v(S^t y)\dd\nu(y)\longrightarrow0
       \qquad\text{as }t,\ tg,\ tgt^{-1}\longrightarrow\infty .
\end{equation}
Here and below tending to infinity in $G$ means leaving every
finite set. For each prescribed value of $tgt^{-1}$ the possible
$t$ form at most one left coset of the centralizer, now of infinite
index. Such a coset has zero density along any left \Fo{} sequence,
by comparing it with arbitrarily many disjoint left translates.
Thus the average on the left of \eqref{eq:fc} tends to zero.
By the mean ergodic theorem on the base the limit is
$\mu(E_g)\int v\dd\nu$. The second factor is positive, since a
deterministic letter would give zero relative entropy. We have
proved $\mu(E_g)=0$ in this case.

By countability there is a measurable subgroup $H_y$ equal to the
total stabilizer almost surely, and
\begin{equation}\label{eq:conjugate}
                   H_{S^t y}=tH_y t^{-1}
\end{equation}
simultaneously for all $t$ on a conull invariant set. The cardinality
is constant almost surely by base ergodicity. Suppose it is
infinite. Given $M$ and $\delta>0$, choose a finite $K\ni e$ such
that $|K\cap H_y|\ge M$ except on a set of measure less than $\delta$.
For $t\in F\setminus\partial_K F$ with
$|K\cap H_{S^t y}|\ge M$, the class $tH_y$ contains at least $M$
sites of $F$, by \eqref{eq:conjugate}. The expected number of
classes meeting $F$ is at most
\[
             |F|/M+\delta |F|+|\partial_K F|.
\]
Given $Y$, the letters on each class coincide almost surely. Hence
$\hY(\mu)\le(1/M+\delta)\log|A|$, a contradiction. The finite
subgroups form a countable space. Its ergodic invariant probability
is uniform on one finite conjugacy class.

\subsection{Restriction to a section and its inverse}

More generally, suppose $H_y$ is an assignment as in
\eqref{eq:conjugate}, ranging over one finite conjugacy class
of finite subgroups with $H_y\le\Stab_S(y)$. Temporarily require
only that the total stabilizer \emph{contain} $H_y$. Fix a
representative $H$ and write
\[
   Y_0=\{y:H_y=H\},\quad N=N_G(H),\quad d=[G:N],\quad K=N/H.
\]
Let $\nu_0$ be the normalized restriction to $Y_0$. Choose
representatives $D$ for the left cosets $G/N$, with $e\in D$.
The sets $S^rY_0$, $r\in D$, partition the base modulo null sets
and have equal measure. The $N$-action on $Y_0$ is ergodic, since
the union of the $d$ translates of an $N$-invariant subset is
$G$-invariant. As a compact model for the base action of $K$ we
can take the closed space $\Fix_Y(H)$ with the law $\nu_0$.

Restrict and normalize the law over $Y_0$. The identities
$x_{th}=x_t$ for $h\in H$ allow the recoding
\begin{equation}\label{eq:vec}
      z_{nH}=(x_{rn})_{r\in D}\in A^D,\qquad n\in N .
\end{equation}
This is a name for the right shift of $K$, with the full original
name recoverable using the chosen representatives. Conversely, from
any law on this new alphabet over $\nu_0$ decode on $Y_0$ and average
the $d$ translates by $D$. The decoded law over $Y_0$ is $N$-invariant,
so the average is $G$-invariant. These operations are inverse. They
preserve weak convergence in both directions on their respective
spaces. The only noncontinuous restriction involved in testing
cylinders can be handled by approximating $1_{Y_0}$ in $L^1(\nu)$,
since the base law is fixed.

Write $\lambda_0$ for the recoded law of $\lambda$. The entropy
conversion is
\begin{equation}\label{eq:normalization}
               h_{Y_0}(\lambda_0)=d|H|\,\hY(\lambda).
\end{equation}
To verify it, take a two-sided \Fo{} sequence $F_i$ in $G$.
For completeness such sets follow by convolving a finitely
supported probability almost invariant on the left with one almost
invariant on the right. The convolution has both estimates in
$\ell^1$. Integration of the boundary sizes of its superlevel sets
gives the corresponding $\ell^1$ differences, while their sizes
integrate to one. Choosing a level by the ratio of the sums and
increasing the finite lists gives the sequence.

We have $|F_i\cap N|/|F_i|\to 1/d$ by left invariance and the
coset partition. The sets $B_i=(F_i\cap N)H$ differ from
$F_i\cap N$ by $o(|F_i|)$ sites by right invariance. They are
left \Fo{} in $N$, so $B_i/H$ are left \Fo{} in $K$. Also
$DB_i$ differs from $F_i$ by $o(|F_i|)$ sites by left invariance.
On the base piece $S^rY_0$, reading $F_i$ amounts to reading
$F_i r$ on $Y_0$, again within $o(|F_i|)$ sites of $F_i$.
Each added or removed letter costs at most $\log|A|$. Over $Y_0$
the block $DB_i$ has exactly the information in the recoded block
on $B_i/H$. Now $|F_i|/|B_i/H|\to d|H|$, proving
\eqref{eq:normalization}.

Joinings restrict and return by the same operations. Under the
averaging map the letter mismatch becomes the expected fraction
of disagreements in the $D$-vector at the identity of $K$.
This fraction is between $1/d$ times the indicator of unequal
vectors and that indicator. Consequently
\begin{equation}\label{eq:recost}
        d^{-1}\bar d_{\nu_0}(\lambda_0,\mu_0)
        \le \dy(\lambda,\mu)
        \le \bar d_{\nu_0}(\lambda_0,\mu_0).
\end{equation}

\subsection{Restoring unrestricted competitors}

The competitors in Definition~\ref{def:fd} might give no mass at
all to names fixed by $H_y$. Fix an order on the alphabet and
replace any competing name by
\[
                    (P_y x)_t=\min_{h\in H_y} x_{th}.
\]
The map over $Y$ is equivariant by \eqref{eq:conjugate} and
its image is fixed by $H_y$. For $\lambda_j\Rightarrow\mu$ its
mismatch at $e$ tends to zero. Indeed the event can be tested
using finitely many letters and the indicators of the finitely
many possible values of $H_y$, again approximated in $L^1(\nu)$.
The mismatch vanishes under $\mu$. The correction changes
$\hY$ by $o(1)$ by \eqref{eq:Fano}. Thus we may restrict to the
corrected competitors. Equations \eqref{eq:normalization}
and \eqref{eq:recost} prove the equivalence of relative finite
determination before and after recoding.

When $H_y$ is the actual total stabilizer, the recoded total action
of $K$ is free. The group is still infinite, countable and amenable.
Apply Corollaries~\ref{cor:erg} and \ref{cor:factors} to obtain
both directions of the classification in Theorem~\ref{th:fd}.
A graph over the base is a factor of the one-letter extension, so
the zero-rate converse holds as well.

\section{Two levels and a finite kernel}\label{sec:examples}

Here are two explicit forms of the stabilizer obstruction. Both
use $G=\Z\times\Z/2\Z$ and the one-point base. In both cases we can
verify the pressure bound directly. All logarithms are natural.

Let $\mu$ be the law of independent fair bits indexed by $\Z$,
repeated on the two levels in each column. Write for any invariant
law $\lambda$ on $\{0,1\}^G$
\[
       U_n=x_{(n,0)},\qquad D_n=\ind_{\{x_{(n,1)}\ne x_{(n,0)}\}} .
\]
The first $N$ columns have $2N$ sites. Hence
\[
       h_G(\lambda)=\tfrac12 h_\Z(U,D)
          \le \tfrac12\big(h_\Z(U)+h_\Z(D)\big).
\]
In particular $h_G(\mu)=\tfrac12\log 2>0$. The vertical flip fixes
every name of $\mu$ almost surely. A nondegenerate independent
product indexed by $G$ is free, ruling out such an isomorphism.

An estimate valid for all competitors is
\begin{equation}\label{eq:columns}
    \dbar_G(\lambda,\mu)\le
      \sqrt{\tfrac12(\log2-h_\Z(U))}
                     +\tfrac12\pr_\lambda(D_0=1).
\end{equation}
Apply Lemma~\ref{lem:product} to the lower row for the horizontal
action and lift the joining to the two rows by conditioning on
the lower one. Repeat the coupled fair bits on both levels. The
upper row has cost at most the lower cost plus the probability of
a defect. Average the two vertical translates to obtain an invariant
joining for $G$.

\subsection{Zero potential on a stable shift of finite type}

Let $W$ require equality on each column. Replacing both letters
by their minimum is equivariant and has cost at most the defect
probability. This proves stability in the sense of
Corollary~\ref{cor:stable} at every law on $W$, uniformly near the
compact set of such laws. On $W$ the unique measure of maximal
entropy is $\mu$ and \eqref{eq:columns} gives
\[
     \dbar_G(\lambda,\mu)\le\sqrt{h_G(\mu)-h_G(\lambda)} .
\]
For $\osc{\psi}\le r$ the pressure remainder at zero is bounded by
$\sup_{b\ge0}\{-b+r\sqrt b\}=r^2/4$.

\subsection{A continuous potential on the full shift}

A bounded penalty per defect would allow a small density of defects
to earn too much entropy. Instead charge a little at every site
preceding the next defect. Put
\begin{equation}\label{eq:wait}
      w=(1+\inf\{n\ge0:D_n=1\})^{-1},
\end{equation}
with value zero if the set is empty. This is continuous. For every
stationary binary defect process,
\begin{equation}\label{eq:gap}
                     h_\Z(D)\le 2\E w .
\end{equation}
To prove this, specify the number of ones in a block of length $N$,
then the successive lengths $k\ge1$ of the runs ending at the next
one, including that one. The trailing zeros are determined. For
each fixed number of ones the weights $\prod(k+1)^{-2}$ sum to at
most one, since $\sum_{k\ge1}(k+1)^{-2}<1$. The entropy bound
against these weights yields
\[
 H(D_{[0,N)})\le \log(N+1)+2\E\sum_{\rm runs}\log(k+1)
                      \le \log(N+1)+2N\E w .
\]
Indeed the sum of the translates of $w$ in such a run is
$\sum_{i=1}^k1/i\ge\log(k+1)$. This proves \eqref{eq:gap}.

Take $\phi=-2w$. The deficit from $\frac12\log 2$ satisfies
\[
  b(\lambda)=\tfrac12\log2-h_G(\lambda)-\lambda(\phi)
       \ge \tfrac12(\log2-h_\Z(U))+\lambda(w).
\]
Equality to zero holds exactly for $\mu$. By \eqref{eq:columns}
and $\pr_\lambda(D_0=1)\le\lambda(w)$,
\[
      \dbar_G(\lambda,\mu)\le\sqrt{b(\lambda)}+b(\lambda)/2 .
\]
Thus $\mu$ is finitely determined even for unrestricted competitors.
For the pressure of the full shift, \eqref{eq:profile} gives
\[
                 \Rf_\mu(r)\le\frac{r^2}{4(1-r/2)},\qquad 0\le r<2 .
\]
Both examples satisfy the two pressure and distance conditions
(Bb) and (Bc) of \cite[Theorem~A]{Austin26}, with stability.
The product they describe lives on the quotient by the vertical
subgroup. The full-shift example also gives a direct check of
the distinction for \cite[Definition~2.4 and Theorem~2.5]{Austin26}.
For the equal-entropy clause, choose $p\in(0,1/2)$ with
$\Hb(p)=\frac12\log2$. The independent $G$-shift with this bias
is finitely determined by Lemma~\ref{lem:product}. It has the
same entropy as $\mu$, but is free. The two actions cannot be
isomorphic.

\section{Fitting together the base components}\label{sec:components}

Pressure is optimized over a fixed base law. It can impose the
correct distribution of the letters on each component without
making the components share an entropy. We give the details of
the passage to components because no uniform modulus of finite
determination is assumed.

Write $\nu=\int \nu_s\dd\rho(s)$ for the ergodic decomposition and
let $s=s(y)$ be the corresponding invariant component map. We
may take $s$ to be the invariant probability $\nu_s$ itself.
Disintegrate every extension over $s$, writing its component laws
as $\lambda_s$. These are invariant almost everywhere. We have
\begin{align}
 \hY(\lambda)&=\int \hY(\lambda_s)\dd\rho(s),\nonumber\\
 \dy(\lambda,\mu)&=\int\bar d_{\nu_s}(\lambda_s,\mu_s)\dd\rho(s).
 \label{eq:split}
\end{align}
The first identity follows by conditioning block entropies on $Y$,
which already knows $s$, and using bounded convergence. For the
second, disintegrate a joining in one direction and integrate
optimal joinings in the other.

Here are details of measurability for this and the choices below.
The relation describing joinings with given marginals is closed on
compact spaces of laws. The minimum cost is lower semicontinuous
on pairs with common base law, so the optimal relation is Borel.
The entropy rate as a function of the total law, allowing the base
law to vary, is Borel by \eqref{eq:ent} using a fixed increasing
sequence of finite measurable partitions generating the Borel
sets of $Y$. Measurable choices in this section may be taken
after completion of the parameter measure by the
Jankov--von Neumann uniformization theorem
\cite[Theorem~18.1]{Kechris}. All the parameter and law spaces
are standard Borel. Analytic sets are measurable for the completed
probability measure.

\begin{lem}\label{lem:components}
A law is relatively finitely determined over $\nu$ if and only if
$\mu_s$ is relatively finitely determined over $\nu_s$ for almost
every $s$.
\end{lem}
\begin{proof}
If the component property fails on a set of positive measure,
there is a fixed $\eps>0$ such that on a set of positive measure
we can, for every $j$, find an extension $\gamma$ with
\[
   d_w(\gamma,\mu_s)<1/j,\qquad
   \hY(\gamma)>\hY(\mu_s)-1/j,\qquad
   \bar d_{\nu_s}(\gamma,\mu_s)>\eps .
\]
Here $d_w$ is a metric for weak convergence on the common compact
space of laws. For each rational $\eps$ and integer $j$ the
existence set is analytic by the preceding Borel descriptions.
Choose the competitors measurably for each $j$ and use $\mu_s$
elsewhere. Integrating contradicts relative finite determination
by bounded convergence on continuous tests and \eqref{eq:split}.

Conversely, let $\lambda_j$ converge with entropy to $\mu$.
Assume the component property almost everywhere. By
Lemma~\ref{lem:mix} the laws $\mu_s$ are ergodic. The distributions
of the pairs $(s,\lambda_{j,s})$ are probabilities on a compact
product of spaces of invariant laws. Under any subsequential
weak limit, the conditional barycentre of the second coordinate
given $s$ is $\mu_s$. In fact, testing with $a(s)\gamma(b)$ for
continuous $a,b$ and second coordinate $\gamma$ amounts to testing
$\lambda_j$ with $a(s(y))b(y,x)$. The first factor can be
approximated in $L^1(\nu)$ by continuous functions of $y$.
Extremality of $\mu_s$ among invariant laws now forces the
conditional distribution to be the point mass at $\mu_s$.

It follows that $\lambda_{j,s}\Rightarrow\mu_s$ in probability
over $s$. To see this, restrict to a compact set of arbitrarily
large $\rho$-measure on which $s\mapsto\mu_s$ is continuous and
apply the closed-set inequality to pairs there at distance at
least a fixed positive number from the graph in their second
coordinate. Every subsequence therefore has a further subsequence
with weak convergence for almost every $s$. Along it, upper
semicontinuity on each fixed base makes the positive part of
$\hY(\lambda_{j,s})-\hY(\mu_s)$ tend to zero almost everywhere
and in $L^1$. The integrals converge by \eqref{eq:split}, so the
negative parts also tend to zero in $L^1$. Pass to a further
subsequence for almost sure convergence of rates. The component
hypothesis, bounded convergence and \eqref{eq:split} give
$\dy(\lambda_j,\mu)\to0$ along this subsequence. This suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pressure}]
For necessity, uniqueness and Corollary~\ref{cor:factors} give
\eqref{eq:R}. A product over $Y$ restricts to a product with the
same vector on almost every component. Its rate is the entropy
of this vector, and at positive entropy its action is free.

Conversely, the first assertion of Theorem~\ref{th:fd} gives
uniqueness and relative finite determination. By
Lemma~\ref{lem:components} and Corollary~\ref{cor:erg}, for almost
every $s$ there is an isomorphism over $\nu_s$ to the product
with a single chosen probability vector $p$ of the common entropy.
Freeness passes to almost every component in the positive-rate case.
We can choose joinings giving these isomorphisms measurably.
Indeed, being a graph in each direction is Borel by the
prediction criterion in Theorem~\ref{th:graphs}, now using
predictors from fixed countable generating algebras. For Borel
measurability of the criterion no boundary restriction is needed.
Integrate these joinings over $s$. Since $s$ is determined on
both sides by $y$, the conditional laws are still point masses
in both directions. This gives the desired isomorphism over $\nu$.
\end{proof}

\subsection{Reading all three conditions from pressure}\label{sec:reading}

In Theorem~\ref{th:pressure} we can dispense with prior knowledge
of the equilibrium. First test for a linear derivative $L$ in
\eqref{eq:R} on the space of continuous $\psi$ with $\osc{\psi}<\infty$.
Every equilibrium $\mu$ then satisfies $L(\psi)=\mu(\psi)$,
by testing the two signs of $t\psi$ as $t\downarrow0$. Thus $L$
has a unique continuous extension in the uniform norm to all
continuous functions, since functions local in the name are dense.
We now give pressure tests for the remaining conditions.

Fix a compatible metric $d_Y$ on $Y$ and finite sets $K_n$
increasing to $G$. For $g\ne e$ use the functions
\[
 u_{g,n}(y,x)=
  \max(0,1-n d_Y(S^g y,y))\prod_{t\in K_n}\ind_{\{x_t=x_{tg}\}} .
\]
They decrease to the indicator of the fixed set of $R^g$.
The freeness test is $\lim_n L(u_{g,n})=0$ for every $g\ne e$.

The relative entropy is $h=P_\nu(\phi)-L(\phi)$. For each invariant
Borel set $B$ in the base, form the scalar
\begin{equation}\label{eq:componenttest}
 P_\nu(\ind_B\phi)-\nu(B^c)\log |A|-L(\ind_B\phi).
\end{equation}
Both evaluations at the measurable potential are defined by
approximating $\ind_B$ by continuous weights in $L^1(\nu)$. The
error is uniform over all competitors, bounded by $\|\phi\|_\infty$
times the error in the weight. On $B$, the restriction of an
equilibrium for $\phi$ is already optimal. Otherwise a better law
there could replace it, by \eqref{eq:split}. Off $B$ the uniform
independent name optimizes the zero potential. Hence
\eqref{eq:componenttest} equals the integral of $\hY(\mu_s)$ over
the components belonging to $B$. The second condition says precisely
that this scalar equals $\nu(B)h$ for all such $B$. It suffices to
use inverse images under the component map of a countable generating
algebra. The third condition requires the freeness test only if $h>0$.

\section{One potential for a family of constrained pressures}
\label{sec:extension}

A constraint may considerably simplify the pressure calculation.
When can we reproduce that calculation on the full shift?
The issue is uniformity. We want a single continuous potential
that works even after we change the reward within a prescribed
ball. In the absolute case this gives a connection between
$\dbar$-stability \cite[Definition~3.1]{Austin26} and freezing.
For prescribed equilibrium sets and freezing see Hedges
\cite[Theorem~1 and Corollaries 2--3]{Hedges}. For $G=\Z^d$,
Chazottes, Kucherenko and Quas \cite[Theorem~A]{CKQ} construct
explicit potentials freezing on the measures of maximal entropy
of an arbitrary subshift, with estimates on the variation. Here
we ask for equality of a family of pressure functions.

\subsection{An equivalence on an ergodic base}

Let $W\subset Y\times A^G$ be closed and invariant, with
$K=\{\lambda\in\cE_\nu(A):\lambda(W)=1\}$ nonempty. Write
$P_{\nu,W}$ for the pressure restricted to $K$. We give the product
space any compatible metric and write $d_W$ for distance to $W$.

\begin{thm}\label{th:stable}
If $\nu$ is ergodic, the following are equivalent.
\begin{enumerate}
\item $W$ is stable over $\nu$. This means that
$\dy(\lambda_j,K)\to0$ whenever every weak limit point
of $(\lambda_j)$ in $\cE_\nu(A)$ belongs to $K$.
\item For every continuous $\phi$ on the product, $r>0$ and
$\eps>0$, there is a nondecreasing continuous $\rho$,
zero at zero and strictly positive on $(0,\infty)$, such that
\begin{align}
 \|\rho\|_\infty
 &\le\log |A|+\max\phi-\min\phi+r+\eps,\nonumber\\
 P_\nu(\phi-\rho(d_W)+\psi)
 &=P_{\nu,W}(\phi+\psi)\qquad(\osc{\psi}\le r).
 \label{eq:all}
\end{align}
For every such $\psi$ the equilibrium sets also agree.
\item For arbitrarily large $r$ there is a continuous $g$ vanishing
on $W$ such that $P_\nu(g+\psi)=P_{\nu,W}(\psi)$ for all
$\osc{\psi}\le r$.
\end{enumerate}
\end{thm}
\begin{proof}
Assume stability. Consider the largest possible gain from
leaving the constraint, estimated by
\[
 u(\lambda)=\inf_{\kappa\in K}
  \{\hY(\lambda)-\hY(\kappa)+(\lambda-\kappa)(\phi)
                        +r\dy(\lambda,\kappa)\}.
\]
For every perturbation in the ball we have
\begin{equation}\label{eq:gain}
 \hY(\lambda)+\lambda(\phi+\psi)-P_{\nu,W}(\phi+\psi)\le u(\lambda)
\end{equation}
by Proposition~\ref{prop:dual}. The function $u$ is convex.
Indeed relative entropy is affine on $\cE_\nu(A)$, since revealing
a binary mixing label changes each block entropy by at most $\log 2$.
Joinings can be mixed in both marginals together, and $K$ is convex.

We claim that $u$ is upper semicontinuous. Suppose
$\lambda_j\Rightarrow\lambda$. Fix $\kappa\in K$ and use
Lemma~\ref{lem:lift} to lift $\lambda_j$ towards an optimal joining
of $\lambda,\kappa$. Its new second marginals converge weakly to
$\kappa$. By stability, change them to $\kappa_j\in K$ at cost
$o(1)$ in $\dy$. The change costs $o(1)$ in entropy by
\eqref{eq:Fano} and preserves weak convergence. The triangle
inequality then gives
\begin{align*}
 \limsup_j\dy(\lambda_j,\kappa_j)&\le\dy(\lambda,\kappa),\\
 \limsup_j\big(\hY(\lambda_j)-\hY(\kappa_j)\big)
                   &\le \hY(\lambda)-\hY(\kappa).
\end{align*}
The second line uses \eqref{eq:lift}. Taking the infimum over
$\kappa$ proves the claim. In particular the positive part $u_+$
is convex, upper semicontinuous, zero on $K$ and bounded above by
$b=\log|A|+\max\phi-\min\phi+r$.

\subsect{Paying for the gain by a continuous function}
Any function $f$ with these four properties satisfies
$f(\lambda)\le b\lambda(W^c)$. Indeed the two normalized
restrictions to $W$ and $W^c$, when defined, still have base
law $\nu$ by ergodicity. Apply convexity. Write
$v_n=\min(1,nd_W)$. For every $\delta>0$ some $n$ satisfies
\[
             f(\lambda)<b\lambda(v_n)+\delta
                       \quad\text{for all }\lambda\in\cE_\nu(A).
\]
The strict inequalities describe an increasing open cover of a
compact space. The residual function $(f-b\lambda(v_n))_+$ has
the same properties with bound $\delta$.

Start with $u_+$ and iterate, using bounds $b,\delta_1,\delta_2,\ldots$
with positive $\delta_i$ of sum less than $\eps/2$. The uniform sum
of the resulting penalties $b v_{n_0},\delta_1v_{n_1},\ldots$ is
a continuous nondecreasing function of $d_W$ whose integral
dominates $u_+$. Add $(\eps/2)v_1$ to get strict domination for
every $\lambda$ giving mass to $W^c$. This proves the second
assertion by \eqref{eq:gain}. Taking $\phi=0$ gives the third.

\subsect{Recovering distance from pressure}
Proposition~\ref{prop:dual} gives
\begin{equation}\label{eq:setcost}
 r\dy(\lambda,K)=\sup_{\osc{\psi}\le r}
                 \left(\lambda(\psi)-\max_{\kappa\in K}\kappa(\psi)\right).
\end{equation}
Indeed for every strictly smaller number than the left side,
finitely many tests suffice by compactness of $K$ to exceed that
number at each $\kappa$ with at least one test. The compact convex
set of vectors of their differences $(\lambda-\kappa)(\psi_i)$
is disjoint from the closed orthant of vectors with every entry
at most that number. Strict separation gives nonnegative weights,
which we normalize to a probability vector. The convex combination
of the tests works on all of $K$.

By the third property the right side of \eqref{eq:setcost} is at
most $\log|A|-\hY(\lambda)-\lambda(g)$. If every weak limit point
belongs to $K$, then $\lambda_j(g)\to0$ for each fixed $r,g$.
Take $j\to\infty$ and then arbitrarily large $r$. This proves
stability.
\end{proof}

Two features of the equivalence are worth recording. If the
perturbations instead form a compact set in the uniform norm, no
stability is needed to obtain \eqref{eq:all} and equality of the
equilibrium sets on that family. Take for $f$ the positive part
of the maximum of the left side of \eqref{eq:gain} over the family.
This is convex and upper semicontinuous by compactness and joint
upper semicontinuity. Use the same proof with $r$ in the bound
replaced by the largest range $\max\psi-\min\psi$ in the family.

For a nonergodic base, even a single equality at $\psi=0$ in the
third property can fail despite stability. Give
$Y=\{0\}\cup\{1/n:n\ge1\}$ the trivial action and positive mass
at every point. Allow both letters everywhere over $0$, and only
the constant zero name on the other fibres. This constraint is
closed and stable. Replace all names over $1/n$ by zero. The cost
tends to zero on every finite list of isolated fibres as the laws
approach $K$, and the remaining cost is bounded by the tail mass.
But any continuous $g$ vanishing on $W$ is uniformly small on the
fibres $1/n$ for large $n$. Using independent fair bits on just
one of them in place of the zero name increases the objective
strictly above $P_{\nu,W}(0)$.

\subsection{An explicit penalty for a continuous retraction}

Suppose we have a continuous equivariant retraction
$(y,x)\mapsto(y,P_yx)$ onto $W$. We may now use any base law.
The entropy gained by leaving $W$ includes the cost of locating
the modified letters. To pay for this cost, choose
$F_0=\{e\}$ and successively
\[
     F_j=F_{j-1}\sqcup F_{j-1}g_j,\quad
        g_j\notin F_{j-1}^{-1}F_{j-1}.
\]
For a binary name $D$ put
\[
 w_*(D)=(\log3)\sum_{j\ge1}2^{-j}
                \ind_{\{\exists t\in F_j:D_t=1\}}.
\]
It is continuous and zero at the all-zero name. For any stationary
binary process we have $h_G(D)\le\E w_*(D)$. To see this, split
$F_n$ down to singletons by the above recursion. Record first
whether $F_n$ contains a one. At each occupied node specify which
of its children are occupied. There are three possibilities.
Empty nodes incur no cost. All $2^{n-j}$ nodes at size $2^j$
are right translates of $F_j$. By the entropy chain rule,
\[
  2^{-n} H(D_{F_n})\le 2^{-n}\log 2+
  (\log3)\sum_{j=1}^n2^{-j}\pr(\exists t\in F_j:D_t=1).
\]
The infimum in \eqref{eq:ent} suffices, even though the sets used
need not be \Fo{}.

\begin{prop}\label{prop:retract}
For a continuous potential $\phi$ on $W$ and $r_0>0$, put
\[
 D_t=\ind_{\{x_t\ne(P_yx)_t\}},\qquad
 \phi_*(y,x)=\phi(y,P_yx)-w_*(D)-(\log|A|+r_0+1)D_e .
\]
For all $\osc{\psi}\le r_0$, $P_\nu(\phi_*+\psi)=P_{\nu,W}(\phi+\psi)$
with the same equilibrium sets.
\end{prop}
\begin{proof}
Write $X'=P_YX$. Given $Y$ and the corrected block, the original
block can be specified by $D$ on that block and the letters at the
defects. Thus
\[
    \hY(X)\le\hY(X')+\E w_*(D)+(\log|A|)\E D_e .
\]
The gain in the reward is at most $r_0\E D_e$ by the joining of
$X$ with $X'$. This leaves a strict loss if $\E D_e>0$. Otherwise
$X=X'$ almost surely by invariance and countability.
\end{proof}

\section{The exact pressure remainder in a random environment}
\label{sec:signs}

The product occurring in an isomorphism need not resemble the
letters of the original name. In the following calculation the
original letters are independent conditional on the environment,
but their distributions can differ from site to site. This makes
the optimal remainder accessible without constructing a change of
coordinates.

\subsection{An extremal one-letter reward}

Suppose $y\mapsto p_y$ is a continuous family of probability
vectors on $A$ with locally constant support. Let $W$ require
$x_t\in\operatorname{supp}p_{S^t y}$ for each $t$. Take
$\phi(y,x)=\log p_y(x_e)$ on $W$. For each letter the set where
its probability is positive is clopen, so every positive entry is
bounded away from zero uniformly by compactness. Write $\mu_y$ for
$\bigotimes_{t\in G}p_{S^t y}$ and $\mu$ for the law obtained by
integrating over $\nu$. In this subsection pressure is taken on
$W$ and perturbations use the ambient seminorm.

\begin{thm}\label{th:exact}
The pressure of $\phi$ is zero, $\mu$ is its unique equilibrium,
and for all $r\ge0$ we have
\begin{equation}\label{eq:exact}
  \Rf_\mu(r)
   =\int\max_{I\subset A}\left\{
     \log\big(1+(e^r-1)p_y(I)\big)-r p_y(I)\right\}\dd\nu(y)
   \le r^2/8 .
\end{equation}
The same supremum is obtained with perturbations depending only on
$(y,x_e)$. If the base is ergodic, this extension is relatively
Bernoulli of relative entropy $\int H(p_y)\dd\nu(y)$.
\end{thm}
\begin{proof}
For a competing law $\lambda$ on $W$ the mean divergence
$\int \KL(\lambda_y|_F\,\|\,\mu_y|_F)\dd\nu(y)$ divided by $|F|$
tends to $-\hY(\lambda)-\lambda(\phi)$ by expansion and
\eqref{eq:ent}. This is nonnegative, with value zero at $\mu$.
Thus the pressure is zero.

Order the sites of $F$. At a site $t$ let $q$ be the predictive
law for $\lambda$ given $y$ and the earlier letters, and put
$p=p_{S^t y}$. The same sequential coupling as in
Lemma~\ref{lem:product} costs $\|q-p\|_{\TV}$ in conditional
expectation, where total variation is the maximum difference
on a subset. The divergence charge is $\KL(q\|p)$ in the chain
rule. For every such pair
\[
 r\|q-p\|_{\TV}-\KL(q\|p)
 \le\max_{I\subset A}
   \{\log(1+(e^r-1)p(I))-rp(I)\}.
\]
Indeed, for fixed $I$ the maximum of $rq(I)-\KL(q\|p)$ is the
logarithm in this formula, by nonnegative divergence from $p$
tilted by $e^{r\ind_I}$. Sum over the ordered sites, divide by
$|F|$, integrate over the base and use \eqref{eq:finitecost}.
The coupling cost bounds the optimal block cost from above.
Equation~\eqref{eq:profile} now gives the required upper bound.

For the other direction choose the first maximizing subset $I(y)$
in a fixed list. Use the reward $r\ind_{\{x_e\in I(y)\}}$ and,
as competitor, the conditionally independent law tilted by this
reward at each site with the environment shifted to that site.
The rate is the integral of the entropies of its one-site vectors,
so the one-site identity gives equality. The chosen subsets are
measurable. To obtain continuous rewards, approximate the finite
vector of choice indicators by continuous probability weights as
in Proposition~\ref{prop:dual}. Keep the same competitor.
The two reward integrals change by arbitrarily little with no
increase in oscillation.

For $s\in[0,1]$ the second derivative of
$\log(1+(e^r-1)s)$ is a Bernoulli variance and is at most $1/4$.
The centered expression and its first derivative vanish at zero.
This proves the last bound in \eqref{eq:exact}. The pressure
criterion within $W$ gives uniqueness. In fact the constraint is
stable at every law on it, by changing each forbidden letter to the
first allowed one at the same site. The cost is the probability
of a forbidden letter at $e$, a continuous function of the law.

For an ergodic base and positive average letter entropy, the total
action is free. To see this, put $v(y)=1-\sum_a p_y(a)^2$ and
choose $\delta>0$ with $\nu\{v\ge\delta\}>0$. For almost every
$y$ infinitely many $t$ satisfy $v(S^t y)\ge\delta$, by the mean
ergodic theorem and passage to an almost surely convergent
subsequence of averages. Fix $g\ne e$. If $S^g y=y$, choose
infinitely many disjoint pairs $t,tg$ with this property. Their
two letter laws agree, and the probability of equality in each pair
is at most $1-\delta$. Independence excludes fixation.
Corollaries~\ref{cor:stable} and \ref{cor:erg} now prove the
isomorphism assertion, including the zero-rate case.
\end{proof}

For example take two fixed environments with equal positive masses
and two strictly positive binary vectors of different entropies.
The total action is free, the equilibrium is unique, and the
quadratic bound holds on the full shift. There can be no relative
product with a single probability vector. This proves necessity
of the component condition independently of the stabilizer issue.

\subsection{Signs at the available sites}

Take $G=\Z$, let the environment be a stationary binary mask $y$
and let $\rho=\nu\{y_0=1\}$. Use $A=\{-1,0,1\}$ and constrain
$|x_t|=y_t$ for all $t$. Write $\xi$ for fair independent signs
at the available sites conditional on $y$. Adding $(\log2)y_0$
to the potential of Theorem~\ref{th:exact} gives the zero potential
on $W$ and changes the pressure by a constant. Thus
\begin{equation}\label{eq:mask}
        P_{\nu,W}(0)=\rho\log2,\qquad
        \Rf_\xi(r)=\rho\log\cosh(r/2) .
\end{equation}
The reward $r\ind_{\{x_0=1\}}$ achieves the supremum. Only sites
with two choices contribute.

The same formula holds on the full shift on any prescribed
bounded range of radii, for the potential in
Proposition~\ref{prop:retract} with $\phi=0$. Retain each
allowed letter and correct each forbidden one to zero or to
$+1$ according to the mask. The coefficient $\rho/8$ at the
origin is sharp.

\subsection{The exact price of a finite kernel}

Take a one-point base and a finite normal subgroup $H$ of $G$,
of order $m$. Require binary letters to be constant on each coset
$tH$. Taking the minimum on the coset gives a continuous
equivariant retraction. Fix $r_0>0$ and use the full-shift
potential $\phi_*$ of Proposition~\ref{prop:retract} with
$\phi=0$. The unique equilibrium $\mu$ is the lift of fair
independent bits on $G/H$. For every $0\le r\le r_0$,
\begin{equation}\label{eq:kernel}
           \Rf_\mu(r)=m^{-1}\log\cosh(mr/2).
\end{equation}
Indeed pressure and maximizers on this ball agree with those
on the constraint. For constrained laws the rate is the quotient
rate divided by $m$, by \eqref{eq:normalization}, and the
distance is unchanged by \eqref{eq:recost} since $d=1$. In
\eqref{eq:profile} with constrained competitors, multiply the
objective by $m$. The result is precisely the quotient
optimization at radius $mr$. Theorem~\ref{th:exact} for fair
bits on the quotient proves \eqref{eq:kernel} and uniqueness.
The optimal quadratic coefficient is $m/8$. In particular, the
two-level example of Section~\ref{sec:examples} has the sharp
coefficient $1/4$ on its constraint.

\subsection{The squarefree mask}

For the M\"obius function, take a uniform independent residue
$z_p$ modulo $p^2$ for each prime $p$ and put
\[
            y_t=\ind_{\{t\not\equiv z_p\bmod p^2\ \mathrm{for\ all}\ p\}} .
\]
Its law, the Mirsky law, is ergodic by the Chinese remainder
theorem on each finite product and approximation. It satisfies
$\rho=\prod_p(1-p^{-2})=6/\pi^2$. In particular, the sharp quadratic
coefficient in \eqref{eq:mask} is $3/(4\pi^2)$.

To specify the arithmetic interpretation, write $\mu_{\rm ar}$ for
M\"obius and $\lambda_{\rm ar}(n)=(-1)^{\Omega(n)}$ for Liouville,
counting prime factors with multiplicity. The empirical law of
$(|\mu_{\rm ar}|,\mu_{\rm ar})$ on positive integers is $\xi$.
Here is the input for this identification. In a fixed finite
window first truncate the squarefree tests to primes at most $P$.
The truncated mask is periodic with the required finite residue
law. For each nonempty set of distinct offsets, the product of the
corresponding Liouville signs averages to zero on each of the
finitely many progressions of this period by Vojdanovski's
ordinary affine correlation theorem \cite[Theorem~1]{V}.
The forms have positive leading coefficient and pairwise distinct
roots. One may translate the window to have nonnegative offsets.
For each such offset $t$ the number of errors up to $N$ in the
truncated test is at most $(N+t)\sum_{p>P}p^{-2}$. Letting $N$
and then $P$ tend to infinity gives the assertion, by expanding
finite sign indicators into products and using
$\mu_{\rm ar}=|\mu_{\rm ar}|\lambda_{\rm ar}$. See also
\cite[Theorems 3.1 and 4.1]{ELR} for the mask and
\cite[Lemma~4.6 and Proposition~4.9]{EKLR} for the law of signs.

The pressure calculation itself applies to the probabilistic law
without an arithmetic theorem. It keeps the entire mask law fixed.
Maximizing entropy over all invariant laws on the topological
support would allow the mask distribution to change.

\par
\subsect{Arithmetic input and assistance}
For the arithmetic identification we use Vojdanovski's work with
Codex \cite{V}, which invokes the Dirichlet case of
\cite[Corollary~1.2]{OAI}. Our earlier Lean~4.35.0 check
of the affine input used the compact GRH formalization from
Alp\"oge's work with Claude \cite{Alpoge}, as described in
\cite[closing note]{Pouly}. None of the relative isomorphism or
pressure arguments here has been formalized. OpenAI Codex (GPT-6)
provided substantial assistance with research, proofs, literature
searches, writing, internal review and preparation of the files.
No part is claimed to have been verified and understood by a human.

\end{document}